\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black,
  pdftitle={A Structured Search for Nonlinear Orthomorphisms of F2 8 for Masking},
  pdfauthor={Poyi Liu}
}

\newtheorem{lemma}{Lemma}

\newcommand{\F}{\mathbb{F}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\LambdaFive}{\Lambda_5}

\title{A Structured Search for Nonlinear Orthomorphisms of $\F_2^8$ for Masking}
\author{Poyi Liu}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We conduct a systematic search within specified structured switch families for a nonlinear complete mapping (orthomorphism) $\theta$ of $\F_2^8$ whose graph-code dual distance is five and whose largest normalized Walsh coefficient at total weight five is strictly less than one. Such a map would retain the degree-at-most-four mean-independence criterion while eliminating deterministic individual weight-five character leaks. An exact evaluator confirms the linear baseline and rejects three published differentially $4$-uniform orthomorphisms: each nonlinear example has graph-code dual distance two. For a guaranteed-complete switch family around the baseline, we combine exact safe-support and forced-affine screens with a Fourier-sparsity degree bound. The rank-one screen forces every admissible correction to be affine. The rank-two search finds no nonlinear correction in the quotient-dimension-four or quotient-dimension-five cases; the bound closes the higher-degree gap in the screened quotient-dimension-five cases. For rank-three output switches, structural reduction and finite enumeration eliminate the full family. These are bounded negative results for specified construction families, not a no-go theorem for nonlinear orthomorphisms of $\F_2^8$.
\end{abstract}


\section{Motivation and scope}

Let $V=\F_2^8$, regarded as an additive group. A complete mapping (orthomorphism) of $V$ is a map $\theta:V\to V$ such that both $\theta$ and $\eta_\theta=\theta+\id$ are permutations. This is the additive-group form of the classical complete-mapping condition \cite{HallPaige}. Such maps provide complete-mapping share encodings. For
\[
  E_\theta(x;r)=(x+r,\ x+\theta(r)),\qquad r\leftarrow V,
\]
the share sum is $s_0+s_1=\eta_\theta(r)$ and is uniform for each secret $x$.

Our preprint on complete-mapping masking \cite{LiuTheory} proves that every complete mapping of $V$ has graph-code dual distance at most five, while the linear map $\theta_5$ attains distance five. The question here is whether a nonlinear orthomorphism can attain that same distance while avoiding deterministic individual characters at the first nonzero weight. We make no claim to a complete search over all orthomorphisms.

\paragraph{Security-model boundary.}
The distance and Walsh criteria below describe the algebraic, degree-limited mean-independence model analyzed in that preprint \cite{LiuTheory}. They do not prove standard probing security, PINI, SNI, glitch or transition robustness, or resistance to measured power or EM leakage; code-based masking research distinguishes such algebraic criteria from attack-based evaluations \cite{ChengMasking}. Any eventual candidate would require separate circuit-level proofs and measurements.

\section{Graph Walsh criteria}

For $a,b\in V$, define
\[
 W_\theta(a,b)=\sum_{x\in V}(-1)^{\langle a,x\rangle+\langle b,\theta(x)\rangle}.
\]
This is the vectorial Walsh transform, a standard tool in Boolean-function analysis \cite{CarletBoolean}.
The graph-code dual distance and the weight-five peak are
\[
 d(\theta)=\min_{(a,b)\ne(0,0),\,W_\theta(a,b)\ne0}
   \bigl(\wt(a)+\wt(b)\bigr),\qquad
 \LambdaFive(\theta)=\frac1{256}
   \max_{\wt(a)+\wt(b)=5}|W_\theta(a,b)|.
\]
This graph-code interpretation relates Walsh support to dual distance \cite{MacWilliamsSloane,CarletLeakage}.
We also record the weight-five spectral mass
\[
 B_5(\theta)=2^{-16}\sum_{\wt(a)+\wt(b)=5}W_\theta(a,b)^2.
\]

For the encoding above, the character indexed by $(a,b)$ has expectation
\[
 \mathbb E_r\!\left[(-1)^{\langle a,s_0\rangle+\langle b,s_1\rangle}\right]
 =(-1)^{\langle a+b,x\rangle}\,\frac{W_\theta(a,b)}{256}.
\]
Thus $d(\theta)=5$ gives secret-independent means for all characters of total weight at most four. The condition $\LambdaFive(\theta)<1$ rules out a perfectly deterministic mean for each individual character of total weight five. It does not by itself rule out every deterministic degree-five statistic formed by combining characters.

\section{Evaluator and initial candidates}

The supplied evaluator checks both permutation conditions, computes the complete graph Walsh transform by fast Walsh--Hadamard transforms, and reports $d$, $\LambdaFive$, $B_5$, coordinate algebraic degree, and differential uniformity. The latter two are conventional S-box descriptors and are not substitutes for the graph-Walsh criteria.

\begin{table}[ht]
\centering
\small
\caption{Metrics reported for the linear baseline and three published nonlinear orthomorphisms. $N_5$ is the number of nonzero weight-five graph Walsh coefficients; the first-layer column gives count / maximum absolute coefficient at weight $d$.}
\label{tab:candidates}
\begin{tabular}{@{}l c c c c c c@{}}
\toprule
Map & Nonlinear & $d$ & First layer & $\LambdaFive$ & $B_5$ & Degree / $\Delta$ \\
\midrule
$\theta_5$ & no & 5 & $24/256$ & $1$ & $24$ & $1/256$ \\
Menyachikhin, Table 8, row 1 & yes & 2 & $48/32$ & $0.203125$ & $8661/512$ & $7/4$ \\
Menyachikhin, Table 8, row 2 & yes & 2 & $49/36$ & $0.1875$ & $17379/1024$ & $7/4$ \\
Menyachikhin, Table 8, row 3 & yes & 2 & $49/52$ & $0.203125$ & $17535/1024$ & $7/4$ \\
\bottomrule
\end{tabular}
\end{table}

The three piecewise-linear field maps were reconstructed from the published 15-coset exponent vectors over $\F_2[z]/(z^8+z^4+z^3+z+1)$ with primitive element $z=3$ and subgroup $H=\langle z^{15}\rangle$ of order $17$ \cite{Menyachikhin}. Each passed both permutation checks. Their low differential uniformity and reduced $\LambdaFive$ are not enough for the target: each already has a nonzero graph character at weight two. This illustrates why $d=5$ must be imposed before optimizing the weight-five spectrum.

For $\theta_5$, all 24 first nonzero coefficients have magnitude $256$, so $\LambdaFive=1$ and those individual weight-five characters have deterministic means. The target is to find a nonlinear orthomorphism with $d=5$ and $\LambdaFive<1$.

\section{A guaranteed-complete switch family}

Let $L:V\to V$ be an invertible linear map for which $L+\id$ is also invertible. For an output subspace $U\le V$, put
\[
 D=L^{-1}U,\qquad D'=(L+\id)^{-1}U,\qquad K=D+D'.
\]
For any function $v:V/K\to U$, define
\[
 \theta_v(x)=Lx+v(x+K).
\]

\begin{lemma}
Every $\theta_v$ in this family is a complete mapping of the additive group $V$.
\end{lemma}
\begin{proof}
If $\theta_v(x)=\theta_v(y)$, then $L(x+y)=v(x+K)+v(y+K)\in U$, so $x+y\in D\subseteq K$. Hence the two quotient arguments agree, the $v$ terms cancel, and $L(x+y)=0$. Invertibility of $L$ gives $x=y$. The same argument applied to
\[
 x+\theta_v(x)=(L+\id)x+v(x+K)
\]
uses $D'\subseteq K$ and invertibility of $L+\id$ to prove that $\theta_v+\id$ is also a permutation.
\end{proof}

We use $L=\theta_5$. For a graph character $(a,b)$, write $c=a+L^Tb$. Summing over the cosets of $K$ shows that its Walsh coefficient vanishes unless $c\in K^\perp$; when $c\in K^\perp$, it is $|K|$ times a Walsh coefficient of the scalar Boolean component $b\cdot v$ on $V/K$. Consequently, to force $d(\theta_v)\ge5$, each scalar component must have zero Fourier support at every $c\in K^\perp$ for which
\[
 \wt(b)+\wt(L^Tb+c)<5.
\]
These exact safe-support constraints are the basis of the finite searches below.

\section{Rank-one output switches}

For a one-dimensional output subspace $U=\langle u\rangle$, there are $255$ choices of $U$. In every case the quotient $V/K$ has dimension six, all zero-output low-weight constraints pass, and the exact safe Fourier-support set for the single scalar correction has size one in $205$ cases and size two in $50$ cases. A Boolean function with Walsh support of size at most two is affine. Therefore every rank-one correction satisfying the graph-distance constraints is affine, so this switch family contains no nonlinear correction. An independent Python audit and its result file are included in the source archive (see \texttt{anc/independent\_audit/}).

\section{Rank-two output switches}

There are $\genfrac{[}{]}{0pt}{}{8}{2}_2=10{,}795$ two-dimensional subspaces $U$. The supplied scan reports quotient dimension $q=\dim(V/K)$ equal to four for $10{,}540$ subspaces and five for $255$.

\subsection{Quotient dimension four}

For a two-dimensional $U$, there are three nonzero scalar projections of $v$. A Boolean function with Walsh support of size at most two is affine. Therefore a nonlinear vector correction requires at least two of the three allowable safe-support sets to have size at least three. The screen leaves $2{,}020$ quotient-dimension-four subspaces. For each, the run enumerated all $2^{16}=65{,}536$ Boolean functions on the four-dimensional quotient, applied the exact safe-support filters, and checked all compatible pairs $f,g$ with $f+g$ satisfying the third component's constraint.

\noindent\textbf{Reported result:} no nonlinear correction was found in this quotient-dimension-four part of the rank-two switch family.

\subsection{Quotient dimension five}

For $q=5$, $124$ subspaces pass the analogous necessary support-size screen. A safe set of size at most three forces its component affine. The exact scan gives $5$ cases with no such component, $70$ with one, $37$ with two, and $12$ with three. The $49$ cases with at least two forced-affine components are immediately affine. In the $70$ cases with exactly one, the $95$ allowed affine-frequency assignments leave intersections of the other two shifted safe sets of sizes $0$ (14 assignments), $1$ (57), or $2$ (24); thus all three components are affine.

Five cases remain, with safe-set size triples $(7,4,10)$, $(6,4,7)$, $(6,4,8)$, $(4,4,5)$, and $(7,4,6)$. A Boolean function with Fourier sparsity $s\ge2$ has $\mathbb{F}_2$-algebraic degree at most $\log_2 s$ \cite[Sec.~1.1]{GopalanSparsity}. Thus, in each remaining case, two components have degree at most two; their sum, the third component, also has degree at most two. Consequently every candidate in all $124$ cases is covered by the exhaustive degree-at-most-two search. The independent enumeration checks all $65{,}536$ quadratic-or-lower Boolean functions on five variables and $27{,}696$ compatible first-two-component pairs, finding no nonlinear correction.

\noindent\textbf{Result:} no nonlinear correction was found in the quotient-dimension-five part of the rank-two switch family, including degree-three and higher corrections. The safe-support and Fourier-sparsity reductions above show that any correction meeting the graph-distance constraint would already have components of degree at most two.

\section{Rank-three output switches}

There are $\genfrac{[}{]}{0pt}{}{8}{3}_2=97{,}155$ three-dimensional output subspaces. Their quotient dimensions are reported as $q=2$ in $81{,}600$ cases, $q=3$ in $15{,}300$, and $q=4$ in $255$. For each of the seven nonzero output functionals, the scan computes the exact safe Fourier support. A Boolean function whose Walsh support has at most three points must be affine: if its normalized Walsh coefficients are $\widehat f(a)$, then $f^2=1$ gives $\sum_a\widehat f(a)\widehat f(a+c)=0$ for every nonzero $c$; with two or three support points, choosing $c$ as the sum of a pair leaves exactly two ordered terms, whose sum is $2\widehat f(a)\widehat f(b)\ne0$, a contradiction. Thus any scalar component whose safe set has size at most three is affine. Recomputing the span of these forced-affine functionals gives:

\begin{center}
\begin{tabular}{@{}rr@{}}
\toprule
Forced-affine span dimension & Number of subspaces \\
\midrule
3 & 95,558 \\
2 & 1,501 \\
1 & 83 \\
0 & 13 \\
\bottomrule
\end{tabular}
\end{center}

Span dimension three forces every component affine and cannot yield a nonlinear correction. We then exhaustively checked the remaining cases, enumerating all affine-frequency assignments allowed for a basis of each forced-affine subspace and all Boolean functions on the quotient (whose dimension is at most four). In span dimension two, the $1{,}501$ cases comprise $1{,}369$ with $q=3$ and $132$ with $q=4$; the search checked $2{,}074$ affine assignments and all nonlinear Boolean functions allowed by each resulting support intersection. In span dimension one, all $83$ cases were checked across $134$ compatible affine assignments and $8{,}328$ Boolean-function pairs. In span dimension zero, all $13$ cases were checked by enumerating Boolean triples; $55{,}460$ first-two-component pairs were considered and $168$ triples passed all support constraints. No nonlinear correction was found in any case. The counts partition all $97{,}155$ three-dimensional output subspaces.

\section{Discussion and next steps}

The current work establishes neither existence nor nonexistence of a nonlinear orthomorphism meeting the target. It gives exact negative results for three literature candidates and complete searches at output-subspace ranks one through three in the guaranteed-complete switch family around the linear baseline. The results also show why differential uniformity alone is an inadequate selection criterion for this masking objective: all three literature candidates have differential uniformity four but fail the graph-distance constraint at weight two.

The next structured task is to extend the guaranteed-complete switch search to output-subspace rank four and above. The same safe-support and forced-affine reductions may make a finite search practical, but the larger family must be assessed before claiming exhaustive coverage. Constructions outside this switch family and a constrained SAT or pseudo-Boolean search encoding both permutation constraints and all Walsh zero conditions below weight five are also open directions. Any found map should be checked independently for its full Walsh spectrum, implementation cost, decoder cost, constant-time behavior, and suitability for a specified composable hardware security model.

\section{Reproducibility and limitations}

The accompanying starter kit contains an exact evaluator, reports for $\theta_5$ and the three literature candidates, the finite-search programs, and their JSON outputs. It includes the rank-one safe-support screen, the quotient-dimension-five structural audit, and the corrected rank-three completion source and run output. Claude independently recomputed the rank-one safe sets and confirmed agreement with the real graph-Walsh test in all 32,640 affine ground-truth cases. A second implementation recomputes the rank-three safe sets and checks the output components directly; its 844,160 valid triples contain no non-affine case, and 793 ground-truth checks had no mismatches. The rank-zero search checks XOR truth tables exactly, including Walsh cancellations. Claude's run logs and audit reports are included. A separate reader's companion guide is included in the TeX source set. Classical S-box metrics are included for context only. No target nonlinear map has been found, and the family-specific negative searches must not be presented as a general impossibility result.

\section*{AI-assisted research provenance}

Poyi Liu directed the research, selected which analyses to pursue, reviewed the computational evidence, and is responsible for the final manuscript and its claims. OpenAI ChatGPT (Codex) assisted with mathematical auditing, the rank-one and quotient-dimension-five structural analyses, the search scripts, and exposition edits. Anthropic Claude independently reviewed and ran the Python scripts, identified an overrestrictive filter in an initial rank-zero search, supplied a corrected implementation and independent cross-check, and independently audited the rank-one screen against the graph-Walsh ground truth. Google Gemini provided editorial feedback on the abstract's framing and on emphasizing the reusable structural methods. The AI systems provided assistance and are not authors.


\begin{thebibliography}{9}

\bibitem{LiuTheory}
P.~Liu,
\newblock ``Complete-Mapping Masking: Characterization, Equivalence with Inner-Product Masking and Leakage Squeezing, and Finite-Geometry Limits on Linear Couplings,''
\newblock Hexagon preprint, hexagon:2612.02326v1, version 1, December 15, 2026.
\newblock \href{https://hexagonmath.org/2612.02326v1}{hexagonmath.org/2612.02326v1}.

\bibitem{Menyachikhin}
A.~V. Menyachikhin,
\newblock ``Adapted spectral-differential method for construction of differentially 4-uniform piecewise-linear permutations, orthomorphisms, and involutions of the field $\F_{2^n}$,''
\newblock \emph{Discrete Mathematics and Applications}, 35(1):35--61, 2025.
\newblock \href{https://doi.org/10.1515/dma-2025-0003}{doi:10.1515/dma-2025-0003}.

\bibitem{CarletBoolean}
C.~Carlet,
\newblock \emph{Boolean Functions for Cryptography and Coding Theory},
\newblock Cambridge University Press, 2021.
\newblock \href{https://doi.org/10.1017/9781108606806}{doi:10.1017/9781108606806}.

\bibitem{MacWilliamsSloane}
F.~J. MacWilliams and N.~J.~A. Sloane,
\newblock \emph{The Theory of Error-Correcting Codes},
\newblock North-Holland, Amsterdam, 1977.

\bibitem{CarletLeakage}
C.~Carlet, J.-L. Danger, S. Guilley, and H. Maghrebi,
\newblock "Leakage Squeezing of Order Two,"
\newblock in \emph{Progress in Cryptology---INDOCRYPT 2012}, Lecture Notes in Computer Science, vol.~7668, pp.~120--139, Springer, 2012.
\newblock \href{https://doi.org/10.1007/978-3-642-34931-7_8}{doi:10.1007/978-3-642-34931-7\_8}.

\bibitem{ChengMasking}
W. Cheng, S. Guilley, and J.-L. Danger,
\newblock "Information Leakage in Code-Based Masking: A Systematic Evaluation by Higher-Order Attacks,"
\newblock \emph{IEEE Transactions on Information Forensics and Security}, 17:1624--1638, 2022.
\newblock \href{https://doi.org/10.1109/TIFS.2022.3167914}{doi:10.1109/TIFS.2022.3167914}.

\bibitem{HallPaige}
M. Hall and L.~J. Paige,
\newblock "Complete Mappings of Finite Groups,"
\newblock \emph{Pacific Journal of Mathematics}, 5(4):541--549, 1955.
\newblock \href{https://msp.org/pjm/1955/5-4/pjm-v5-n4-p07-s.pdf}{publisher PDF}.

\bibitem{GopalanSparsity}
P. Gopalan, R. O'Donnell, R.~A. Servedio, A. Shpilka, and K. Wimmer,
\newblock "Testing Fourier Dimensionality and Sparsity,"
\newblock \emph{SIAM Journal on Computing}, 40(4):1075--1100, 2011.
\newblock \href{https://doi.org/10.1137/100785429}{doi:10.1137/100785429}.

\end{thebibliography}
\end{document}